\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,urlcolor=blue!60!black,citecolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\K}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\p}{\boldsymbol p}
\title{Critical Exponents of Noisy Harmonic Prediction\\ under Coordinate Budgets}
\author{Atsuo Sadahiro}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider worst-case prediction of a scalar harmonic readout from finitely many noisy initial quadratures. For a common diagonal ellipsoidal error library the normalized squared minimax risk is a scalar multiplier minimum, permitting a finite crossing rule for coordinate selection. Near the threshold at which the worst-horizon risk reaches its no-information value, two moments of the reciprocal error scales control the deficit. On compact semialgebraic phase domains the critical exponent is rational and lies between one and two. For a fixed mask a variance sublevel profile determines the sharp coefficient of fractional powers. A two-dimensional relation torus realizes exponent $28/15$ with 23 modes and a budget of 45 out of 46 coordinates, for both fixed and announced-horizon selection. In contrast, polytopal squared-coefficient domains, including fully independent harmonic phases, admit only linear and quadratic orders for any finite mask family with a common coordinate noise library. For coordinatewise box errors, paired harmonic phase domains admit only linear and quadratic orders. An exact block-cap law gives a matched two-mode example in which box and ellipsoidal errors have different critical exponents despite identical marginal axes. A finite vertex-root rule also gives the leading linear coefficient for fixed-mask polytopes. The results concern deterministic bounded errors, not stochastic noise or recurrence rates to the constructed cusp.
\end{abstract}

\section{Model and recovery formula}
Let $x\in\R^n$ satisfy $\|x\|\le1$, where $n=2N$ for $N$ harmonic modes. The scalar readout is $b(t)^Tx$, with $W=\|b(t)\|^2>0$ independent of time. We divide all squared errors by $W$, writing $p_i=b_i^2/W$ and replacing $b$ by $b/\sqrt W$. Thus $\sum_i p_i=1$. For positive normalized modal weights $m_j$ with $\sum_jm_j=1$, the two masses in mode $j$ are
\[
 p_{j,+}=m_j\cos^2\theta_j,\qquad p_{j,-}=m_j\sin^2\theta_j,\qquad \theta_j=\omega_j t,\qquad \omega_j>0 .
\]
The mask $S$ is chosen from a finite family $\A$ independently of the observed data. Assume the library is nonempty. Its observations are $z_i=x_i+e_i$ for $i\in S$ and the aggregate deterministic error bound is
\[
 \sum_{i\in S} q_i^{\rm phys} e_i^2\le \tau,\qquad q_i^{\rm phys}>0,\quad \tau>0.
\]
The positive physical reciprocals are common to all masks. Write $q_i=q_i^{\rm phys}$ on $S$ and $q_i=0$ off $S$; zero effective reciprocal means omission. The normalized squared risk for a fixed mask and target is
\[
 r_S(\p,\tau)=\inf_{g}\;\sup_{\|x\|\le1,\,\sum_{i\in S}q_i^{\rm phys}e_i^2\le\tau}
 |b^Tx-g(x_S+e)|^2,
\]
where the infimum is over all estimators of the scalar target and $b$ is now the unit-norm readout. Symmetry under coordinate sign changes ensures that this value depends only on the masses. This is not a probabilistic covariance model, and the individual axes need not be below the state radius. Observation of more coordinates cannot worsen the optimal risk because marginal errors remain in the same aggregate bound.

The noiseless initial-coordinate problem and its arithmetic prediction gaps were studied in the preceding preprint \cite{PRED}. Here the central question is the vanishing order of the noisy deficit at saturation, not a rederivation of the noiseless gap formulas. The general connection to optimal recovery from inaccurate information and intersections of quadratic sets is classical; see Foucart and Liao \cite{FL} and Ettehad and Foucart \cite{EF}. We give a diagonal derivation for the scalar readout, to make the subsequent asymptotic arguments explicit. We do not claim novelty for the general existence of an optimal linear recovery map. Worst-case sensor selection under deterministic set-membership errors was already studied by Wang, Sznaier and Dabbene \cite{WSD} using polynomial optimization and convex relaxations; the Kalman-filter selection literature includes the complexity and non-submodularity results of Zhang, Ayoub and Sundaram \cite{ZAS}. The problem here is narrower: scalar harmonic targets, initial coordinate masks and the order of vanishing of the worst-horizon deficit at saturation. Neither generic bounded-error selection nor the difficulty of greedy selection is claimed as a new concept.
\begin{proposition}[Scalar multiplier formula]\label{pr:recovery}
The normalized squared minimax risk over all estimators is
\begin{equation}
 r_S(\p,\tau)=\min_{0\le u\le1}Q_S(u),\qquad
 Q_S(u)=\sum_i\frac{p_i}{1+u(q_i/\tau-1)}.\label{eq:Q}
\end{equation}
Terms with zero mass are omitted and endpoints are interpreted by one-sided limits. In particular $r_S=1$ if and only if $A_S:=\sum_i p_iq_i\le\tau$.
\end{proposition}
\begin{proof}
The zero observation makes $x$ and $-x$ indistinguishable whenever both $\|x\|^2\le1$ and $\sum q_ix_i^2\le\tau$. The squared support in direction $b$ is therefore a lower bound on squared minimax risk. Put $M_u=(1-u)I+u\operatorname{diag}(q_i/\tau)$, $v=M_u^{-1}b$, $L=\|v\|^2$, $E=\sum q_iv_i^2/\tau$. Then $Q=(1-u)L+uE$ and $Q'=L-E$. At an interior minimizer $L=E=Q$, so $x=v/\sqrt Q$ is feasible and has squared readout $Q$. At $u=0$ the derivative condition gives $L\ge E$, and at $u=1$ it gives $L\le E$ (finite $Q$ requires no nonzero hidden readout); the same construction applies by setting $v_i=0$ on null hidden coordinates. The linear estimator with coefficients $c_i=u(q_i/\tau)v_i$ on $S$ satisfies $b-c=(1-u)v$. Its worst absolute error is at most $(1-u)\sqrt L+u\sqrt E\le\sqrt Q$. Thus it attains the lower bound. Convexity of $Q$ and $Q'(0)=1-A_S/\tau$ give the stated saturation criterion.
\end{proof}

For an ordinary cardinality budget $k$, write $s=1-u$ and $d_i=\tau/q_i^{\rm phys}$. For $0<s<1$, the unselected contributions in \eqref{eq:Q} are $p_i/s$ and selection reduces the objective by $(1-s)p_i/[s(1-s+sd_i)]$. Consequently one may select the $k$ largest scores $p_i/(1-s+sd_i)$ for each $s$ and then minimize in $s$. Nonidentical scores cross at most once, since cross multiplication gives an affine difference. Thus at most $1+n(n-1)/2$ intervals require scalar convex minimizations, including endpoints. This is a finite candidate reduction, not a general bit-complexity guarantee. Nonnested optima can occur: the S02 rational audit of $b=(7,8,8,2)$ and $d=(4/25,1/4,1/4,1/100)$, with unnormalized squared readout norm 181, gives unique optimal sets $\{1\}$ for $k=1$ and $\{2,3\}$ for $k=2$. Their respective unnormalized squared risks are enclosed in $[177.687760683275,177.687760683276]$ and $[143.080218000508,143.080218000509]$. The parent audit certifies strict separation from every competing subset; this example concerns a specified readout, not an entire orbit.

For homogeneous reciprocals $q^{\rm phys}=1$ and $\tau=\epsilon^2$, the noiseless hidden mass $j$ determines the noisy risk as
\[
 r_S=\begin{cases}(\epsilon\sqrt{1-j}+\sqrt{1-\epsilon^2}\sqrt j)^2,& j<1-\epsilon^2,\\ 1,&j\ge1-\epsilon^2,\end{cases}
\quad 0\le\epsilon<1.
\]
For $\epsilon\ge1$ the risk is one. This follows by maximizing over the observed and hidden block norms, and is monotone nondecreasing in $j$; thus the noiseless mask optimum and the corresponding horizon extrema transfer through the scalar map. The S01 archive also studies the resulting gain and saturation-time laws.

\section{Saturation thresholds and moment bounds}
For a nonempty compact mass domain $\K$ put $D_S=1-r_S$. The announced-horizon and fixed-library deficits and their thresholds are
\begin{align*}
 D_A(\tau)&=\min_{\p\in\K}\max_{S\in\A}D_S, &c_A&=\min_{\p\in\K}\max_{S\in\A}A_S,\\
 D_F(\tau)&=\max_{S\in\A}\min_{\p\in\K}D_S, &c_F&=\max_{S\in\A}\min_{\p\in\K}A_S.
\end{align*}
Both definitions optimize an estimator for each announced target; only the order of the mask choice differs. The risk at the worst horizon is $W(1-D_A)$ or $W(1-D_F)$. We always have $D_F\le D_A$ and $c_F\le c_A$. A positive threshold $c$ is approached from below at $\tau=c(1-\delta)$, $\delta\downarrow0$.

\begin{lemma}[Moment estimate]\label{lem:moment}
For a fixed mask and phase let $a_i=q_i/\tau-1$, $M=\sum p_i a_i=A_S/\tau-1$ and $V=\sum p_i a_i^2$. When $M>0$,
\begin{equation}
 \min\left\{\frac M4,\frac{M^2}{8V}\right\}\le D_S\le
 \min\left\{M,\frac{K_0M^2}{4V}\right\},\label{eq:bounds}
\end{equation}
where $K_0\ge1$ bounds $1+ua_i$ from above for $0\le u\le1$. If $M/V\to0$ with the $a_i$ uniformly bounded, $D_S\sim M^2/(4V)$.
\end{lemma}
\begin{proof}
Rewrite $1-Q_S(u)=uM-u^2\sum p_i a_i^2/(1+ua_i)$. Since $a_i\ge-1$, the choice $u=\min(1/2,M/(4V))$ gives a lower bound $uM/2$. The upper bound follows from denominators at most $K_0$, maximizing the resulting quadratic, and $u\le1$. For the equivalence any maximizing $u$ is at most $K_0M/V$ by nonnegativity of the optimum. On this shrinking interval the sum is $V(1+o(1))$ uniformly. The test $u=M/(2V)$ and the quadratic upper bound give the same leading term. Endpoint limits preserve the inequalities.
\end{proof}

For a finite family, $K_0$ and $V$ are uniformly bounded when $\tau\in[c/2,c]$. At every phase some mask satisfies $A_S\ge c_A$, so \eqref{eq:bounds} gives a universal positive quadratic lower bound on $D_A$. At a critical phase where $\max A_S=c_A$, the state $\sqrt{1-\delta}\,b$ is feasible in the zero-record intersection of every mask, yielding the upper bound $D_A\le\delta$. For fixed selection only masks with individual threshold $c_S=c_F$ can contribute near $c_F$; the others saturate at their worst phase. Thus, for either positive threshold,
\begin{equation}
 L\delta^2\le D(\tau)\le\delta\qquad(0<\delta\le\delta_0),\label{eq:global}
\end{equation}
with model-dependent $L>0$. The bounds permit intermediate powers; they do not imply a linear/quadratic dichotomy.

\section{Rational exponents and sharp fixed-mask profiles}
\begin{theorem}[Semialgebraic phase domains]\label{thm:semialg}
Let $\K$ be compact semialgebraic in the mass simplex. At a positive threshold, $D_A$ and $D_F$ each have a leading law $D\sim C\delta^\nu$ with $C>0$ and $\nu\in\Q\cap[1,2]$. With real algebraic defining data, the threshold and coefficient are real algebraic. The result applies to harmonic orbit closures described by a full integer relation basis.
\end{theorem}
\begin{proof}
The graph of the support value of Proposition~\ref{pr:recovery} is specified by polynomial quantified constraints: append $b_i^2=p_i$, $b_i\ge0$, use both quadratic bounds on $x$, and express existence of an attaining vector and a bound for every feasible vector. Compactness gives attainment. Its continuity in $b$ follows from boundedness of the unit ball; for $0<\tau'<\tau$ the vector $\sqrt{\tau'/\tau}\,x$ remains feasible, giving continuity in $\tau>0$ uniformly. Quantifier elimination in the real closed field therefore gives semialgebraic value graphs, also for the compact-domain minima and finite maxima. The one-variable semialgebraic growth theorem \cite{BPR} supplies a rational leading exponent; \eqref{eq:global} forces its range. For algebraic input data, the singleton threshold and the limit defining $C$ after substitution $\delta=z^b$ for a rational exponent $a/b$ are definable over the real algebraic numbers, hence algebraic.

For the closure of the unshifted harmonic flow put $z_j=e^{2i\theta_j}$. If $H$ is a complete integer relation basis, the standard continuous Kronecker closure is the subgroup $|z_j|=1$, $\prod_j z_j^{H_{\ell j}}=1$. Negative powers are conjugates on the circle. These are real polynomial constraints, and $p_{j,\pm}=m_j(1\pm\Re z_j)/2$. Projection to the masses is semialgebraic. This argument does not assert semialgebraicity of a finite segment of a general irrational orbit.
\end{proof}

Now fix a single mask with $c=\min_{\K}A>0$. Write $g=A/c-1\ge0$ and $V_0=\sum p_i(q_i/c-1)^2$. Define the sublevel profile
\[
 P(s)=\max\{V_0(\p):\p\in\K,\ g(\p)\le s\},\qquad s\ge0.
\]
Compactness gives right continuity at zero, and the exact shifted moments are
\begin{equation}
 M=\frac{\delta+g}{1-\delta},\qquad
 V=\frac{V_0+2\delta g+\delta^2}{(1-\delta)^2}.\label{eq:shift}
\end{equation}
\begin{theorem}[Profile law]\label{thm:profile}
For a fixed mask, let $D=\min_{\K}D_S$. If $P(0)>0$, then $D\sim\delta^2/(4P(0))$. If $P(s)\sim Hs^\alpha$ for $H>0$, $0<\alpha<1$, then
\begin{equation}
 D\sim\frac{((2-\alpha)/\alpha)^\alpha}{H(2-\alpha)^2}\,\delta^{2-\alpha}.\label{eq:profile}
\end{equation}
If $P(s)=O(s)$, then $D=\Theta(\delta)$. If $P$ vanishes near zero, $D=\delta$ for sufficiently small $\delta$.
\end{theorem}
\begin{proof}
For positive $P(0)$ take a critical point maximizing $V_0$; the moment equivalence gives the upper asymptotic. At a true minimizing point the upper $O(\delta^2)$ excludes the $M/4$ branch in the lower bound. Bounded $V$ then gives $g=O(\delta)$ and $V$ bounded below. By compactness $V\le P(0)+o(1)$, and $M/V\to0$ proves the matching lower asymptotic.

For the fractional case choose a maximizer of $P(y\delta)$ for any fixed $y>0$. Its $g\le y\delta$ and $V_0\sim H(y\delta)^\alpha$ give $M/V\to0$ and upper coefficient $(1+y)^2/(4Hy^\alpha)$. This is $o(\delta)$ at the unscaled level. At a minimizer, \eqref{eq:bounds} hence forces $D\ge M^2/(8V)$, and first forces $g\to0$. Locally \eqref{eq:shift} gives $V\le C_1(g^\alpha+\delta^2)$. Dividing the lower moment bound by $\delta^{2-\alpha}$ shows that both $g/\delta\to\infty$ and $g/\delta\to0$ are impossible along any minimizing subsequence. Thus $y=g/\delta$ stays in a compact subset of $(0,\infty)$, and the lower moment bound yields $V\ge C_2\delta^\alpha$. The sharp moment equivalence applies uniformly to minimizers. Since $V_0\le P(g)$, its lower coefficient is at least $(1+y)^2/(4Hy^\alpha)+o(1)$. Minimization in $y$ gives $y=\alpha/(2-\alpha)$ and \eqref{eq:profile}.

If $P(s)=O(s)$, \eqref{eq:shift} gives $V\le C_3(g+\delta)$ near the critical set. The lower moment bound gives $D_S\ge C_4\delta$ there and a positive uniform floor away from it. If $P$ is locally zero, $V_0=0$ forces $g=0$ and $D_S=\delta$ in that neighborhood; elsewhere the positive floor proves exactness for small $\delta$.
\end{proof}
The profile determines the fixed-mask exponent, not an arbitrary competing-mask optimization. Finite fixed-library choice takes the largest deficit among masks attaining the largest threshold. For a semialgebraic profile these cases exhaust the possible orders: a positive leading exponent of $P$ is rational and either below one or at least one.

\section{One-dimensional contacts and a genuine budget example}
For a fixed mask on a compact nontrivial time interval or a commensurate period, a degenerate critical point satisfies $V_0=0$. In every mismatched harmonic pair only one quadrature has mass, and its reciprocal is $c$. The other (possibly omitted) coordinate has reciprocal $c(1+d_j)$. At such a point $t_0$, with $h=t-t_0$, the exact local expressions are
\[
 g(t_0+h)=\sum_j m_jd_j\sin^2(\omega_jh),\qquad
 V_0(t_0+h)=\sum_jm_jd_j^2\sin^2(\omega_jh).
\]
If $g$ is not identically zero, analyticity gives finitely many critical points on the compact interval. Group equal frequencies in the first sum and remove zero aggregate coefficients. The Vandermonde matrix of the remaining distinct squared frequencies implies a first nonzero contact $g=\gamma h^{2m}+O(h^{2m+2})$, with $m$ at most their number, and $V_0=vh^2+O(h^4)$, $\gamma,v>0$. For all-degenerate critical points the largest $m$ determines the profile exponent $1/m$; the profile coefficient is the largest $v\gamma^{-1/m}$ among contacts of that order. Theorem~\ref{thm:profile} therefore yields exponent $2-1/m$ (linear order for $m=1$). A nondegenerate critical point gives a quadratic law. When $g$ is identically zero, either $P(0)>0$ or the exact linear law holds. This is a one-dimensional classification, not a general subtorus contact classification.

For example, for two modes with frequencies $1,2$ and equal weights, physical reciprocals $(1,5,1,1)$ and budget three, the distinguished mask omits the last sine quadrature. With $x=\sin^2t$ it has $c=1$, $g=2x^2$ and $V_0=10x-2x^2$. All masks have $A\le1$ at $x=0$. At a witness $x=y\sqrt\delta$ with fixed $y>0$, the other three masks have $A$ equal to $1-x/2$, $1/2+5x/2$ and $1/2+4x-2x^2$, all strictly below $1-\delta$ for small $\delta$. They saturate. The distinguished-mask lower bound and this witness, with $y=1/\sqrt6$, imply
\[
 D_A\sim D_F\sim\frac{2\sqrt6}{45}\,\delta^{3/2}.
\]
All four possible three-coordinate masks are admissible. This simpler example also holds on any window $[0,T]$, $T>0$, since the witness approaches time zero. The construction below instead uses a two-dimensional incommensurate closure.

\section{Beyond reciprocal-integer contacts with a 45-coordinate budget}
\begin{theorem}[Budgeted curved contact]\label{thm:cusp}
There is an equal-weight 23-mode harmonic system with frequencies in $\Q(\sqrt2)$, a two-dimensional phase closure, positive rational physical reciprocals, and all 45-of-46 masks admissible, such that $c_A=c_F=1$ and
\begin{equation}
 D_A\sim D_F\sim \frac{225(14\gamma)^{2/15}}{784v_y}\,\delta^{28/15},\qquad
 \gamma=\frac4{69},\quad v_y=\frac{18593}{188416}.\label{eq:cusp}
\end{equation}
\end{theorem}
\begin{proof}
Use two independent base phases $\theta,\phi$, with $x=\sin^2\theta$, $y=\sin^2\phi$, and set $f=(x^2-y^3)^2+x^5$. The finite Fourier expansion in $e^{2i\theta},e^{2i\phi}$ has coefficients
\[
 L_{ab}=C_4(a)C_0(b)-2C_2(a)C_3(b)+C_0(a)C_6(b)+C_5(a)C_0(b),
\]
where $C_k(n)=(-1)^n\binom{2k}{k-n}/4^k$ for $|n|\le k$, zero otherwise. For one representative of each nonzero opposite pair of indices let $h_{ab}=-4L_{ab}$ and retain only nonzero coefficients. This gives 23 frequencies $|a+b\sqrt2|$, all distinct and positive; $(1,0),(0,1)$ occur, so the base flow has dense image in a two-dimensional closure. Pairing conjugates and evaluating at zero yields $f=\sum h_{ab}\sin^2(a\theta+b\phi)$. The minimum coefficient is uniquely $h_{20}=-3/4$, checked directly from the finite binomial formula.

Put $q^{\rm phys}_{ab,+}=1$ and $q^{\rm phys}_{ab,-}=1+23\gamma h_{ab}$, except that $q^{\rm phys}_{20,-}=1/16$. All are positive. The distinguished mask $S_0$ omits precisely $(2,0,-)$, making its effective reciprocal zero, as required by $1+23\gamma h_{20}=0$. Every other selected reciprocal is at least $1/2$. Then $A_{S_0}=1+\gamma f\ge1$, and at the origin every mask has $A\le1$. Both thresholds equal one. Reflection symmetry $h_{a,-b}=h_{a,b}$ gives
\[
 V_0=23\gamma^2\sum h_{ab}^2\sin^2(a\theta+b\phi)
     =v_x x+v_y y+O((x+y)^2),
\]
where the exact coefficient sums give $v_x=160487/423936$ and $v_y$ as in \eqref{eq:cusp}. For $f\le s/\gamma=z$, $x\le z^{1/5}$ and $y^3\le z^{2/5}+\sqrt z$. Thus $x=o(z^{2/15})$, $y\le(1+o(1))z^{2/15}$. Conversely $x=z^{1/5},y=z^{2/15}$ gives equality in $f=z$ and the same leading variance. Hence $P(s)\sim v_y(s/\gamma)^{2/15}$. Theorem~\ref{thm:profile} gives the distinguished-mask minimum in \eqref{eq:cusp}.

For announced selection use the closure witness $x=t^3,y=t^2$, with scale parameter $0<t\le1/256$ (not physical time), and $\delta=14\gamma t^{15}$. At this point $f=t^{15}$, $V/t^2\to v_y$ and $M\tau=15\gamma t^{15}$. Consequently $D_{S_0}/t^{28}\to819200/427639$, precisely the coefficient-minimizing witness of Theorem~\ref{thm:profile} in this scale.

It remains to exclude improvement by another mask at the witness. Choose $\theta=\arcsin t^{3/2}$, $\phi=\arcsin t$. All involved angles have magnitude at most $2(5t^{3/2}+6t)<1/16$. Every cosine square is at least $1/2$. Pure-$a$ sine squares are at least $x$. When $b\ne0$, the angle magnitude is at least $t-10t^{3/2}\ge3t/8$; its sine square is at least $9t^2/256\ge x$. Thus every coordinate included by $S_0$ has physical score $p_iq_i^{\rm phys}\ge x/(2\cdot23)$. The omitted coordinate has score at most $x/(4\cdot23)$. Any different 45-coordinate mask therefore has
\[
 A\le1+\gamma t^{15}-x/(4\cdot23)<1-14\gamma t^{15}=\tau,
\]
since $15\gamma t^{12}<1/(4\cdot23)$. It is saturated and its deficit is zero. At this witness $\max_S D_S=D_{S_0}$. Since $\min_{\K}D_{S_0}\le D_F\le D_A$, the single-mask asymptotic and the announced witness prove \eqref{eq:cusp} for both orders.
\end{proof}
The exponent $28/15$ is not $2-1/m$ for integer $m$. The theorem is about the infinite-horizon closure and genuine budget selection; it does not assert an exact finite hitting time or a universal list of attainable rational exponents.

\section{A dichotomy on polytopal mass domains}
\begin{theorem}[Polytopal dichotomy]\label{thm:poly}
Let $\K$ be a nonempty compact polytope in the mass simplex, with any finite mask family and common positive physical reciprocals. At a positive announced threshold $c_A$, the order of $D_A$ is quadratic if some critical phase has $V_0>0$ for every active mask, and linear otherwise. In particular no fractional powers occur on a full independent harmonic phase torus. The fixed-library deficit also has only linear or quadratic order at a positive threshold.
\end{theorem}
\begin{proof}
At a critical point, if one active mask has $V_0=0$, every positive mass has physical reciprocal $c_A$ and is selected. Any other active mask must cover every positive mass to attain $A=c_A$, so it too has $V_0=0$. Thus either all active masks are degenerate or all are nondegenerate at that point. A critical point of the second kind gives the quadratic upper bound by \eqref{eq:bounds}; inactive masks remain saturated for small $\delta$, and \eqref{eq:global} gives the lower bound.

Otherwise all active masks at all critical points are degenerate. For each mask form the polytope
\[
 \K_S=\{\p\in\K:A_S\ge A_T\text{ for all }T\in\A\}.
\]
On this cell, $g=A_S/c_A-1\ge0$ and $V_0$ are affine and nonnegative. Every vertex with $g=0$ has $V_0=0$. The maximum of $V_0/g$ over the finitely many remaining vertices, or zero if none, is some finite $C_0$. Convex combinations of vertices give $V_0\le C_0g$ throughout every cell. At any phase take an active maximizing mask; \eqref{eq:shift} yields $M\ge g+\delta$, $V\le4(C_0+1)(g+\delta)$ for $0<\delta\le1/2$. Hence \eqref{eq:bounds} implies $D_A\ge\delta/[32(C_0+1)]$, and \eqref{eq:global} gives the linear upper bound. The same affine-cell proof applies to each single fixed mask, and the finite maximum over threshold-maximizing masks preserves the dichotomy. Fully independent phases give the product polytope $p_{j,+}+p_{j,-}=m_j$ with nonnegative masses.
\end{proof}
For the two-mode three-coordinate example of Section 4, write independent masses $((1-x)/2,x/2,(1-y)/2,y/2)$. The top-three score sum is at least $1+2x-\min(5x/2,1/4)\ge19/20$, by subtracting the smallest score from the total $1+2x$. Equality holds at $x=1/10,y=1/2$. Every active mask has positive $V_0$ there; hence the independent torus has threshold $19/20$ and quadratic order. Thus the fractional law depends on the arithmetic restrictions, not just the noise axes. The proof of Theorem~\ref{thm:poly} does not extend to arbitrary mask-dependent covariance shapes. A second sufficient condition excluding fractions on any compact harmonic phase domain is equality of the two physical reciprocals within each mode: if reciprocals differ between modes, every active critical mask has positive $V_0$ because each mode carries positive total mass; if all reciprocals equal $q$, a threshold below $q$ likewise implies a nondegenerate critical point, whereas threshold $q$ means every phase has a mask covering its support and $D_A=\delta$ exactly.

\subsection{The sharp linear coefficient for a fixed mask}
\begin{theorem}[Vertex-root coefficient]\label{thm:linearcoef}
Let $\K$ be a nonempty compact mass polytope for one fixed mask, with $c=\min_\K A>0$. Suppose all critical points satisfy $V_0=0$. For every vertex $v$ define
\[
 f_v(u;\tau)=1-\sum_i\frac{v_i}{1+u(q_i/\tau-1)},\qquad 0\le u<1,
\]
and set $\eta=\sup\{u\in[0,1): f_v(u;c)\ge0\text{ for all vertices }v\}$. Then $0<\eta\le1$ and $D\sim\eta\delta$. The number $\eta$ is the least terminal root among noncritical vertex payoffs, or one if no root lies in $(0,1)$. For rational data it is algebraic.
\end{theorem}
\begin{proof}
On $[0,1-\epsilon]$ the payoff is continuous, affine in mass and concave in multiplier. Sion's minimax theorem \cite{Sion} exchanges the minimum over the polytope and maximum over the multiplier, and the inner mass minimum is attained at a vertex. As $\epsilon\downarrow0$ the truncated maxima increase to the endpoint-limit maximum. Compactness and continuity of each truncated maximum permit passage through the mass minimum: take a convergent subsequence of minimizing masses and compare with each fixed truncation. Thus $D=\sup_{u<1}\min_v f_v(u;\tau)$. Critical vertices have all positive mass on $q_i=c$, so their common payoff is $u\delta/(1-\delta+u\delta)$. Noncritical vertices have positive derivative at zero when $\tau=c$; concavity makes their nonnegative sets intervals beginning at zero, with strictly positive payoff in their interiors. Finiteness gives $\eta>0$.

For any fixed $0<u<\eta$, all noncritical payoffs remain strictly positive near $\tau=c$ and dominate the critical payoff for small $\delta$. Hence $\liminf D/\delta\ge u$. If $\eta<1$, choose $\eta<u_0<1$. Some vertex payoff is negative at $u_0$ and $\tau=c$, hence also near $c$; by concavity and $f_v(0;\tau)=0$ it remains negative for $u\ge u_0$. The supremum therefore is bounded above by the increasing critical payoff at $u_0$, so $\limsup D/\delta\le u_0$. Taking the two limits proves the claim; for $\eta=1$ use $D\le\delta$. Clearing positive denominators on $(0,1)$ gives finite univariate polynomial root comparisons. For a finite fixed library, the largest such coefficient among threshold-maximizing all-degenerate masks gives the linear coefficient, if any exist: other threshold-maximizing masks are quadratic and lower-threshold masks saturate locally.
\end{proof}

\paragraph{Synchronous harmonic realizations.} Take equal positive frequencies, modal masses $h,1-h$, and effective reciprocals $(1,Q,1,0)$ with $Q>1$, $1/Q<h<1$. With $x=\sin^2t$ the domain is a segment from $(h,0,1-h,0)$ to $(0,h,0,1-h)$. Its threshold is one; the origin phase is degenerate. At $\tau=1$ the second endpoint payoff has numerator $u[(hQ-1)-(Q-1)u]$ over a positive denominator. Thus $\eta=(hQ-1)/(Q-1)$. In fact the exact intersection of endpoint payoffs at $\tau=1-\delta$ is
\[
 u=\frac{\tau(hQ-1)}{hQ\tau-hQ+Q-\tau},\qquad f_0=f_1=\eta\delta.
\]
The first payoff increases, and the second has strictly negative derivative at this intersection for small positive $\delta$ (its limiting root is simple). Hence their lower envelope is maximized there and $D=\eta\delta$ exactly near the threshold. Choosing $Q=3$ and $h=(1+2\eta)/3$ realizes any $\eta\in(0,1)$ with one fixed mask.

There is also an ordinary budget-three realization. Use $h=1/2$, physical reciprocals $(1,3,1,1/16)$ and all four three-coordinate masks. The distinguished mask omits the last coordinate, so $A\ge1$ for it, and all masks have $A\le1$ at $x=0$; both thresholds are one. For $0<\delta\le1/16$ the two endpoint payoffs intersect at $u=(1-\delta)/(4-\delta)$, with value $\delta/4$ and opposite derivative signs. The phase $x=9\delta/(4-\delta)$ makes the mixed derivative zero there and hence attains the same deficit. Every competing mask has $A=1-31x/32$ or $A=1/2+33x/32$, strictly below $1-\delta$ on this range. They are saturated. The distinguished-mask lower bound and the common phase give the exact identity
\[
 D_A=D_F=\delta/4,\qquad 0<\delta\le1/16.
\]
This shows that linear order on a harmonic mass polytope need not have unit coefficient, even for ordinary budget selection. The vertex-root theorem does not determine the coefficient for general announced-mask competition.

\subsection{Finite accuracy certificates for announced selection}
\begin{proposition}[Multiplier-grid certificate]\label{pr:grid}
Let $\K$ be a nonempty compact mass polytope and $\A$ a nonempty finite mask family with common positive physical reciprocals. Fix $\tau>0$ and an integer $m\ge1$. With $f_S(\p,u;\tau)=1-Q_S(u)$ define
\[
 L_m=\min_{\p\in\K}\max_{S\in\A,\,0\le j<m} f_S(\p,j/m;\tau),\qquad
 J=\max\{0,\max_i q_i^{\rm phys}/\tau-1\}.
\]
Then $L_m\le D_A\le\min(1,L_m+J/m)$. For rational vertices, reciprocals and $\tau$, $L_m$ is a rational linear-program value; exact feasible primal and dual solutions certify it. Refinement by integer multiples of $m$ makes the lower bounds nondecreasing. The same construction for one mask, followed by a finite maximum, certifies $D_F$.
\end{proposition}
\begin{proof}
For each $S,\p$, the function $f(u)$ is concave on $[0,1)$, with $f(0)=0$ and $f'(0)=A_S/\tau-1\le J$. For $u>0$ and the greatest mesh point $v\le u$, concavity gives $f(v)\ge (v/u)f(u)$, so $f(u)-f(v)\le (u-v)J\le J/m$. The finite endpoint limit is covered by passage to the limit; a negative infinite endpoint cannot increase the supremum. Maximizing over multipliers and masks, and then minimizing over phases, preserves the uniform error bound. The finite maximum of affine functions of mass is minimized by an epigraph LP over the convex weights of the vertices of $\K$. A distribution of dual weights over the finite actions whose weighted payoff is at least $L_m$ at each vertex is a lower certificate. A feasible mass with all grid payoffs at most $L_m$ is an upper certificate for the grid problem. Standard finite LP duality gives equality. For an additional upper bound on the continuous value, evaluate the scalar concave payoffs at this feasible mass: a derivative-sign bracket and its tangent bound give rigorous upper enclosures of their maxima. Taking the smaller of the two upper bounds is valid. This is an elementary accuracy bound, not a generic complexity result or a formula for the leading announced coefficient.
\end{proof}
The S11 audit implements segment domains by an exact rational upper envelope of affine functions; it verifies primal inequalities and dual mixtures separately. In particular for the synchronous budget-three example at $\delta=1/16$, the grid with $m=128$ and scalar tangent bounds gives $D_A\in[0.015621003983,0.015625009284]$ (rounded outwards), containing the exact value $1/64$. Some dual certificates use actions from different masks, so replacing announced optimization by a single fixed-mask value is not justified in general. The S12 audit additionally solves the epigraph LP on two-dimensional independent-phase rectangles by exact integer determinants and nonnegative dual multipliers, independently of the S11 segment solver. In 27 grid problems, every primal optimum equals its dual bound. This tests two-dimensional domains; a general-dimensional implementation is not supplied.

\section{Box errors: recovery and the harmonic dichotomy}\label{sec:box}
We now replace the aggregate ellipsoid by simultaneous coordinate bounds $|e_i|\le\epsilon_i$, where $\epsilon_i^2=\tau r_i$ and $r_i>0$ is common to the library. Both models are deterministic. A general background on worst-case recovery from bounded observation errors is given in \cite{EF}. In this section all target vectors have unit norm. Write $u_i=|b_i|$.
\begin{proposition}[Clipped scalar recovery]\label{pr:box}
For a fixed mask the absolute minimax error is
\[
 \rho_S=\min_{\lambda\ge0}\left\{\frac{\lambda}{2}+\frac{1}{2\lambda}-\frac{1}{2\lambda}\sum_{i\in S}(u_i-\lambda\epsilon_i)_+^2\right\},
\]
with the one-sided limit at zero, and the squared risk is $r_S=\rho_S^2$. An optimal linear estimator has coefficients $\operatorname{sgn}(b_i)(u_i-\lambda\epsilon_i)_+$ on $S$ (zero off $S$) at a minimizing multiplier.
\end{proposition}
\begin{proof}
The zero-record lower bound is the support of the unit ball intersected with the selected box. Work in sign-adjusted coordinates. For $\lambda>0$, maximize each $u_ix_i-\lambda x_i^2/2$ separately, with cap $\epsilon_i$ on selected coordinates and no cap otherwise. The resulting magnitudes are $x_i=\min(\epsilon_i,u_i/\lambda)$ on $S$ and $u_i/\lambda$ off $S$. The displayed expression is the support upper bound. If all positive readout coordinates are selected and their squared caps sum to at most one, their caps are feasible simultaneously, and the limiting direct estimator attains the bound. Otherwise $\|x\|$ is continuous in $\lambda>0$, exceeds one for small $\lambda$, and tends to zero as $\lambda\to\infty$. Choose $\|x\|=1$. This feasible state attains the upper bound. For the displayed estimator $c$, one has $b-c=\lambda x$ in sign-adjusted coordinates, and $c$ is supported on capped coordinates. Its absolute error is bounded by $\|b-c\|+\sum_{i\in S}\epsilon_i|c_i|=b^Tx$. Thus the zero-record lower bound is attained by a linear rule, also among arbitrary estimators.
\end{proof}
For a cardinality budget, the minimizations in mask and multiplier commute. The $k$ largest scores $(u_i-\lambda\epsilon_i)_+$ give the minimizing mask for any positive $\lambda$. There are at most $n+n(n-1)/2$ positive cuts (zeros and affine crossings). On each open interval the selected positive-score set $C$ is fixed, and the multiplier objective is $c_0+(A\lambda+P/\lambda)/2$, with $c_0=\sum_C u_i\epsilon_i$, $A=1-\sum_C\epsilon_i^2$, $P=1-\sum_C u_i^2$. Endpoints and, when applicable, $\lambda=\sqrt{P/A}$ suffice; the positive stationary value is $c_0+\sqrt{AP}$. Thus a finite sweep is possible, not a general bit-complexity claim. For rational $u_i,\epsilon_i$ (before normalization if desired), the squared optimum is a rational or quadratic algebraic number. Uniform pairwise score dominance holds exactly when $u_i\ge u_j$ and $u_i/\epsilon_i\ge u_j/\epsilon_j$, by comparing affine functions up to the zero of the second score. Nonnested optima remain possible: for unnormalized $b=(10,6,4,3)$ and $\epsilon=(7/10,7/20,3/20,7/20)$ the S03 audit gives unique optimal sets $\{3\}$ and $\{1,2\}$ for budgets one and two, with unnormalized squared errors in $[156.383927125072,156.383927125073]$ and $[149.144543170848,149.144543170849]$. This is a pointwise readout example.

A mask saturates ($r_S=1$) exactly when $p_i\le\tau r_i$ on $S$: the unit ball's unique maximizing state is the readout direction. Write $I=\bigcup_{S\in\A}S$ and assume it is nonempty. For the announced order the threshold is therefore $c=\min_{\K} f$, $f=\max_{i\in I} p_i/r_i$. For all positive cardinality budgets the same $I$ gives the same threshold. For a fixed mask replace $I$ by $S$; the fixed-library threshold is the largest of these single-mask thresholds. When $c=0$ the worst-horizon risk is already saturated. In the remainder assume $c>0$.

At a critical phase $p^*$ ($f=c$), let $M=\{i\in I:p_i^*=cr_i\}$ and $\beta=\max_{S\in\A}\sum_{i\in M\cap S}p_i^*$. Call the phase degenerate if $\beta=1$. For a mask with positive critical mass $\beta_S=\sum_{i\in M\cap S}p_i^*$, the pointwise radius for small $\delta=1-\tau/c>0$ is
\[
 \rho_S=\beta_S\sqrt{1-\delta}+\sqrt{(1-\beta_S)(1-\beta_S+\beta_S\delta)}.
\]
Indeed the tied coordinates are capped, and for $\beta_S<1$ the optimal multiplier squared tends to one; all strictly slack coordinates remain uncapped by continuity. For $\beta_S=1$ the direct limiting rule applies. A mask with zero critical mass stays saturated. Rationalization gives deficit asymptotic $\beta_S\delta^2/[4(1-\beta_S)]$ if $0<\beta_S<1$, and exact $\delta$ if $\beta_S=1$.
\begin{theorem}[Box harmonic dichotomy]\label{thm:box}
For a finite closed time window or a full harmonic orbit closure, the announced box deficit is quadratic in order if any critical phase is nondegenerate, and linear in order otherwise. The fixed-library deficit has the same two possible orders: it is linear if at least one threshold-maximizing mask has only degenerate critical phases, and quadratic otherwise.
\end{theorem}
\begin{proof}
At any phase some selectable coordinate has $p_i\ge cr_i$. Its single-cap deficit is
\[
 \frac{(p_i-\tau r_i)^2}{(\sqrt{p_i(1-\tau r_i)}+\sqrt{(1-p_i)\tau r_i})^2}\ge (cr_i\delta)^2,
\]
by the two-block support formula and Cauchy--Schwarz. Extra selected caps cannot reduce the deficit. This gives a uniform quadratic lower bound, while a nondegenerate critical phase gives an upper bound of order $\delta^2$ by the finite mask pointwise formulas.

Suppose all critical phases are degenerate. At each such phase choose a mask containing the whole positive support $M$, for which $\sum_M cr_i=1$. The deficit there is $\delta$, giving an upper bound. Locally let $h$ be an angle displacement in the tangent space of the closure, or a scalar time displacement for a finite window. The mass $z$ outside the original support is bounded by $C_z\|h\|^2$, because these coordinates were zero and their masses are squares of sines. The chosen mask imposes squared norm cap $1-\delta$ on $M$. If $z\le\delta/4$, the two-block support formula gives a deficit at least
\[
 (\sqrt{\delta(1-z)}-\sqrt{(1-\delta)z})^2\ge\delta/16.
\]
If $z>\delta/4$, use the mixed modes (both paired masses positive at the critical phase). On the local linear tangent space the projection onto their angles is injective: otherwise move along a nonzero kernel direction. The mixed masses stay fixed, previously extremal positive masses decrease, and previously zero masses remain strictly below threshold. The resulting phase is still critical by minimality of $c$, but has positive noncritical mass, contradicting degeneracy. Hence some mixed angle displacement is at least $\sigma\|h\|$ for a fixed $\sigma>0$. On a nontrivial finite time window at least one mixed mode must exist, since if all modes were extremal an allowed small one-sided time move would lower $f$ below $c$. Its displacement is proportional to time. Both paired coordinates are in the chosen mask and critical; their derivatives have opposite nonzero signs. Thus a coordinate increases by at least $C_1\|h\|$, and its single-cap deficit is at least $C_1^2\|h\|^2\ge C_1^2 z/C_z> C_1^2\delta/(4C_z)$. The case $C_z=0$ cannot enter this branch. A singleton window uses the pointwise formula. Compactness gives a finite cover of critical neighborhoods; away from them $f$ exceeds $c$ by a positive amount, giving a uniform positive deficit lower bound. This proves the linear order globally. Apply the same proof to each fixed mask. The finite maximum of single-mask deficits ignores lower-threshold masks near the largest threshold, proving the fixed-library assertion.
\end{proof}
The harmonic assumption cannot be dropped from the all-degenerate implication. Take the nonharmonic compact mass path $p(t)=(1/2+t^2,1/2-t-t^2,t)$, $0\le t\le1/4$, all three coordinates measured, $r_i=1$. Its unique critical point is degenerate, with $c=1/2$. For $t=\delta$ and $0<\delta\le1/4$ only the first cap need be active: the other masses satisfy $p_i(1-\tau)\le\tau(1-p_1)$, as follows by expansion. The single-cap deficit is at most $9\delta^2/4$ (its numerator is $(\delta/2+\delta^2)^2$ and its denominator is at least $1/4$). The uniform quadratic lower bound gives quadratic, not linear, order.

\section{Matched geometries and an exact block law}\label{sec:matched}
For common marginal semiaxes the aggregate ellipsoid is contained in the box, which is contained in the ellipsoid with squared scale $k\tau$ for every mask of size at most $k$. Recovery risk monotonicity therefore gives $r^{\rm ell}_S(\tau)\le r^{\rm box}_S(\tau)\le r^{\rm ell}_S(k\tau)$, and survives both orders of optimization. In particular
\[
 c^{\rm box}\le c^{\rm ell}\le k c^{\rm box}.
\]
Both constants are sharp on singleton mass domains (mass concentrated on one selected coordinate, or uniform on a selected $k$-block with equal axes, respectively). This is a set-inclusion fact; matching semiaxes does not mean matching volumes of the uncertainty sets.
\begin{theorem}[Exact block-cap law]\label{thm:block}
Let $\K$ be a compact mass domain, and let a set $G$ be contained in some admissible mask. Suppose $\sum_{i\in G}p_i=\beta>0$ on $\K$, set $c=\beta/\sum_{i\in G}r_i$, and assume there is $p^*\in\K$ with $p_i^*=cr_i$ on $G$ and $p_i^*<cr_i$ on all selectable coordinates outside $G$. Both box thresholds equal $c$; for small $\delta>0$, with $v=1-\delta$,
\begin{equation}
 D_A^{\rm box}=D_F^{\rm box}=1-\left[\beta\sqrt v+\sqrt{(1-\beta)(1-\beta v)}\right]^2.\label{eq:block}
\end{equation}
For $\beta=1$ the deficit is exactly $\delta$; otherwise it is asymptotic to $\beta\delta^2/[4(1-\beta)]$.
\end{theorem}
\begin{proof}
At any mass vector the maximum ratio on $G$ is at least $c$ by the block sum; at $p^*$ all selectable ratios are at most $c$. Thus a mask containing $G$ attains threshold $c$ and no mask can exceed it. Its selected caps impose squared norm cap $\beta v$ on $G$. Since the target squared mass there is $\beta$, the two-block support bound is the bracket in \eqref{eq:block}. At $p^*$ choose a state proportional to the readout on each block, scaling $G$ by $\sqrt v$ and its complement by $\sqrt{(1-\beta v)/(1-\beta)}$ for $\beta<1$. It has norm one, satisfies all $G$ caps with equality, and for small $\delta>0$ satisfies every other selectable cap by strict slack. For $\beta=1$ use the state $\sqrt v b$. This gives a feasible zero-record state for every mask at $p^*$, attaining the bracket. The uniform lower deficit for a mask containing $G$ and the common upper deficit at $p^*$ prove equality for both orders. The asymptotic follows by rationalization.
\end{proof}
\paragraph{Matched two-mode example.} Use the frequencies, weights, reciprocal axes and budget of Section 4: $(1,2)$, equal weights, $q^{\rm phys}=(1,5,1,1)$, $k=3$. For $x=\sin^2t$ the masses are
\[
 ((1-x)/2,x/2,(1-2x)^2/2,2x(1-x)).
\]
On the full periodic closure, for box noise take $G$ as the first pair; $\beta=1/2$, $c=5/12$. At $x=1/6$ the masses are $(5/12,1/12,2/9,5/18)$, so the hypotheses of Theorem~\ref{thm:block} hold. The complementary scaled masses are feasible for $\delta\le1/5$, since $(1+\delta)5/18\le(1-\delta)5/12$. Consequently
\[
 D_A^{\rm box}=D_F^{\rm box}=\frac{1-\sqrt{1-\delta^2}}2\sim\frac14\delta^2,
 \qquad 0<\delta\le1/5.
\]
This box identity also holds for budgets two and four. In contrast the matched ellipsoid at budget three has $c=1$ and deficit asymptotic $(2\sqrt6/45)\delta^{3/2}$. The margin $\delta$ is relative to the respective threshold, not the same absolute noise scale. Together with the independent-torus comparison, this separates the role of error geometry from phase constraints without changing the readout model or marginal axis parameters. Table~\ref{tab:comparison} summarizes the announced order for the same weights, reciprocal axes and budget three.
\begin{table}[htbp]
\centering
\caption{Saturation laws for two equally weighted modes, physical reciprocals $(1,5,1,1)$ and budget three. Each margin is relative to its own threshold.}\label{tab:comparison}
\begin{tabular}{@{}llcc@{}}
\toprule
Error set & Phase domain & $c_A$ & Exponent \\
\midrule
Box & Frequency ratio $1:2$ & $5/12$ & $2$ \\
Ellipsoid & Frequency ratio $1:2$ & $1$ & $3/2$ \\
Ellipsoid & Independent phases & $19/20$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Reproducibility and limitations}
The research sidecar contains an exact rational replay and its certificates. The budgeted cusp audit independently reconstructs the Fourier polynomial and the variance coefficients, encloses individual phase masses with directed square-root intervals, and checks all 45 competing masks at five cusp margins, giving 225 strict saturation checks. The smallest margin is about $4.59\times10^{-73}$. A feasible zero-record vector and a quadratic Cauchy--Schwarz upper bound give 15 rational support enclosures. The polytopal audit enumerates active boundary systems with rational Gaussian elimination, in six banks and 19 budgets: six linear and thirteen quadratic cases. These finite tests are not formal verification or evidence of experimental performance; the analytic arguments give global asymptotics. No rate of actual recurrence to the cusp is asserted. Generic quantifier elimination has not been implemented. The S09 audit additionally reconstructs the Laurent polynomial by sparse multiplication and direct rational unit-circle evaluations (49 phase pairs), checks 1,681 independent-torus rational samples, and supplies 312 directed box support enclosures and exact block witness feasibility at eight margins down to $2^{-96}$. These finite tests support consistency, not formal verification. The box theory is integrated here; homogeneous-noise gain and first-saturation-time laws and some other constructions remain in the pinned parent archive. The S10 audit also verifies 558 rational saddle certificates in 93 synchronous harmonic settings, 280 finite-margin vertex-root brackets, and the exact block witness including its boundary. The S11 audit supplies 216 rational segment grid-LP certificates, including 16 dual mixtures using different masks, and 60 independently reconstructed stationary saddles. The S12 audit supplies 27 rational epigraph-LP certificates on two-dimensional mass rectangles, including exact dual stationarity, and an additional check of the matched box witness at the boundary $\delta=1/5$ and down to $2^{-96}$. The main paper deliberately focuses on critical exponents, explicit harmonic constructions and their sharp coefficients. Historical homogeneous-noise gain and hitting-time laws, and the full sequence of one-dimensional realizations, are retained in the sidecar rather than reproduced in full. External priority and correctness review remain open.

\paragraph{AI-use note.} The mathematical development, derivations, computational checks and drafting used extensive assistance from ChatGPT, with Python used for computational checks. This text is primarily AI-generated. The work has not been externally peer reviewed or formally verified. Priority review remains incomplete. The human contributor's declarations regarding correctness, understanding, funding, conflicts of interest, rights and license are separate from these internal computational checks.

\end{document}